\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.02in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The Beers--Botnan Bar-Count Conjecture in Positive Degrees for Flag Filtrations},pdfauthor={requirebuzz}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{The Beers--Botnan Bar-Count Conjecture in Positive Degrees for Flag Filtrations}
\author{requirebuzz}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We determine the maximum number of nonempty degree-k bars in a
filtration of flag complexes on n vertices over an arbitrary field,
proving the positive-degree bar-count conjecture of Beers and Botnan. We
characterize equality, including tied edge times, and describe the
persistence module of every extremizer. We also identify the joint
convex hull of bar counts across positive degrees, with identical hulls
for strict edge orders and for edge batches. We also determine the exact total persistence among the bar-count maximizers.
\end{abstract}

\subsection{Statements and
conventions}\label{statements-and-conventions}

Fix a field \(F\), an integer \(k\ge 1\), and put \(r=k+1\). Graphs are
simple. The flag complex \(X(G)\) consists of all cliques of \(G\).
Start with \(n\) isolated vertices and insert edges in successive
batches, allowing ties. Count all nonempty barcode intervals in degree
\(k\), including those surviving at the last index, with multiplicity.
Write \(B_k\) for this count. One may append batches to reach the
complete graph for an upper bound. Adding isolated vertices from the
outset also covers filtrations in which vertices enter at different
times in positive homological degrees.

For \(s\ge 1\), let \(M_s(n)=0\) if \(n<2s\). Otherwise write
\(n=qs+b\), \(0\le b<s\), and put

\[
 M_s(n)=(q-1)^{s-b}q^b.
\] For \(n\ge s\) this is the largest product \(\prod_{i=1}^s(n_i-1)\)
for positive integer part sizes totaling \(n\). When the maximum is
positive, it is attained exactly by the balanced sizes, by transferring
a unit from a part to a part smaller by at least two.

\textbf{Theorem 1.} For every such filtration,

\[
 B_k\le M_r(n).
\] For a complete filtration and \(n\ge 2r\), equality holds exactly
when the vertices have a balanced partition into \(r\) parts satisfying
the following condition.

\begin{itemize}
\tightlist
\item
  For every edge \(uv\) inside a part \(P\), the time of \(uv\) strictly
  exceeds the time of each cross edge incident to \(u\) or \(v\), and of
  each cross edge with both endpoints outside \(P\).
\end{itemize}

Call this condition (L). Equivalently, on any \(r+1\) vertices meeting
all parts, the unique internal edge is strictly last. The partition is
unique in the equality case, up to naming the parts. If \(n<2r\), every
count is zero.

This gives a proof of the positive-degree bound in Beers--Botnan,
\href{https://arxiv.org/pdf/2502.21294}{arXiv:2502.21294v1, Section 8,
Conjecture 1}, and supplies an equality criterion. The numerical bound
for \(k=1\) was already known. For \(k=1\) condition (L) allows an
internal edge to precede a cross edge disjoint from it. Thus a balanced
bipartite stage need not occur. This distinction matters for
\href{https://drops.dagstuhl.de/storage/00lipics/lipics-vol332-socg2025/html/LIPIcs.SoCG.2025.14/LIPIcs.SoCG.2025.14.html}{SoCG
2025, Corollary 25 and Section 7}. The issue with the necessity direction has
also been observed in
\href{https://github.com/nazeeh111/open-mathematics/tree/main/problems/06-extremal-persistence}{Nazeeh
Abdul-Hadi's public repository}. The observation itself is not a novelty
claim.

For a small example use parts \(\{u,w,v\}\), \(\{x,y\}\). Insert the
five cross edges other than \(vx\), then \(uw\), then \(vx\), then the
remaining edges. The first five edges give a four-cycle with a pendant
edge. The sixth fills the four-cycle by two triangles and the seventh
creates a new class. The two bars attain \(M_2(5)\). The six-edge graph
contains a triangle.

\subsection{A filtered vertex inequality and exact
duplication}\label{a-filtered-vertex-inequality-and-exact-duplication}

For a finite persistence module \(H_0\to\cdots\to H_N\) define

\[
 \nu(H)=\sum_{t=0}^N\dim\operatorname{coker}(H_{t-1}\to H_t),
 \qquad H_{-1}=H_{N+1}=0.
\] By telescoping, this also equals the sum of kernel dimensions for
maps \(H_t\to H_{t+1}\). The first expression shows monotonicity under
quotients, the second under submodules. The cokernel expression gives
subadditivity on short exact sequences by right exactness at each step.
Thus an exact fragment \(A\to H\to C\) yields
\(\nu(H)\le\nu(A)+\nu(C)\), by taking the two images. The count is
additive on direct sums. For persistence homology \(\nu\) equals the
interval count, directly by evaluation on intervals. Inserting
intermediate steps can only increase the count, by the cokernel
inequality for a composite.

For any vertex \(v\), its filtered link \(L_v\) means the sequence of
links in the stages of \(X\). Use augmented chains, so the link with no
vertices has only the empty face. The relative chains of \((X,X-v)\) are
the shifted augmented link chains, naturally along the filtration. The
homology sequence gives

\[
 B_k(X)\le B_k(X-v)+\nu(\widetilde H_{k-1}(L_v)). \tag{1}
\] If another vertex \(v'\) is nonadjacent to \(v\) at every stage and
has the same neighbors throughout, equality holds. Indeed the map
\(v\mapsto v'\) fixing the other vertices gives a filtered simplicial
retraction to \(X-v\). The homology sequence therefore splits into split
short exact sequences of persistence modules. In particular replacing
one vertex by \(a\ge1\) independent copies contributes exactly \(a-1\)
times the indicated link count in addition to the count for one copy.

\subsection{Merging the endpoints of the last
pair}\label{merging-the-endpoints-of-the-last-pair}

Work with an ordered complete graph on \(h\) labels. Label \(i\)
represents a nonempty independent set of \(w_i\) copies. All edges
between the sets of a given label pair enter simultaneously. For
singleton sets this is any strict edge order. Prove the upper bound in
this weighted setting, with \(n=\sum_i w_i\).

For \(h<r\) there are no \(k\)-simplices. For \(h=r\) there are no
\((k+1)\)-simplices, so the maps on degree \(k\) are injective. The
final join of \(r\) discrete sets has reduced homology concentrated in
degree \(r-1\) of dimension \(\prod_i(w_i-1)\). This follows by
tensoring the augmented chains of the factors and shifting the degree by
\(r-1\). More generally, for a join of \(r\) nonempty complexes its
degree \(r-1\) homology is naturally the tensor product of their reduced
degree-zero homologies. These assertions follow over a field from the
chain formula, by splitting finite chain complexes into homology and
contractible pairs.

Suppose \(h>r\). The last stage has degree-\(k\) homology zero by the
same join calculation, so deleting just this stage preserves the number
of births. Let the removed label pair be \(u,v\), with weights \(a,b\),
and put \(m=a+b\). On the truncated filtration these sets are mutually
nonadjacent. Let \(P,Q\) be the link counts from (1) for one copy of
\(u,v\), respectively. They are independent of the two weights as long
as the vertex in question is present. Let \(C(a,b)\) denote the
truncated count, deleting the corresponding label if its weight is zero.
Repeated use of (1) and exact duplication gives

\[
\begin{aligned}
 C(a,b)&\le C(a,0)+bQ=C(m,0)+b(Q-P),\\
 C(a,b)&\le C(0,b)+aP=C(0,m)+a(P-Q).
\end{aligned} \tag{2}
\] Each endpoint on the right is a complete order on \(h-1\) weighted
labels after deleting repetitions. If \(P\ge Q\) take the first
inequality and otherwise the second. Induction gives the claimed bound.
At equality both upper bounds \(C(m,0),C(0,m)\) are maximal and \(P=Q\),
since a strict inequality of the two link counts would force strict
loss. This observation will control all possible equality cases.

Refining each batch proves the upper bound for tied times. The balanced
complete \(r\)-partite graph, reached by taking all cross edges first,
supplies the lower bound even if we subsequently complete the graph.

\subsection{Sufficiency of (L) for a general
partition}\label{sufficiency-of-l-for-a-general-partition}

Take any partition into \(r\) nonempty parts satisfying (L). At stage
\(t\) let \(Y_t\) be the flag complex obtained by keeping only cross
edges. Then \(\dim Y_t\le k\), and the pure filtration \(Y\) has exactly
\(\prod_i(n_i-1)\) births because its terminal graph is complete
\(r\)-partite. The same argument applies to a weighted order with parts
grouping whole labels, since it contains every edge between distinct
parts. Edges within a single label are always absent.

Consider a cross edge \(e\) added at \(t\) between parts \(A,B\). Any
internal edge already present at \(t\) must be in \(A\) or \(B\), and
disjoint from \(e\), by (L). There is no internal edge at \(t\) meeting
either endpoint of \(e\). Hence no clique containing \(e\) contains an
internal edge. In the relative chains of \((X_t,X_{t-1})\), the new
simplices of \(Y_t\) give a direct summand. Indeed a new simplex outside
\(Y_t\) contains no current cross edge and has no new pure face. The map

\[
 H_k(Y_t,Y_{t-1})\longrightarrow H_k(X_t,X_{t-1})
\] is injective. In each case the birth space is the image of the
absolute group in the relative group, by exactness. Naturality therefore
gives an injection of birth spaces. This proves
\(B_k(X)\ge\prod_i(n_i-1)\), with no balance assumption. In the balanced
case equality follows from the upper bound. 

\subsection{Necessity and uniqueness}

Assume \(n\ge 2r\), let \(q=\lfloor n/r\rfloor\), and write
\(M=M_r(n)>0\). For weighted strict label orders, we prove by induction
on \(h\) that equality gives a balanced partition of the labels by total
weight satisfying (L) on label pairs. At \(h=r\) the assertion follows
from the product formula. At \(h>r\) apply (2). Both orders with a
merged weight \(m\) attain \(M\). Take their partitions from the
induction hypothesis.

Let \(s\) be the total weight of the part containing the merged label in
the first order. Keeping this order and partition fixed and varying just
the merged weight to \(z\ge1\) gives a count affine in \(z\), with slope
\(P\), by exact duplication. The bound from the sufficiency section
gives the affine lower bound

\[
 M\frac{s-m+z-1}{s-1}.
\] At \(z=m\) the two expressions agree. Since \(m\ge2\), comparison at
\(m-1,m+1\) implies \(P=M/(s-1)\). The same holds with \(Q\) in the
second order. By \(P=Q\) both merged parts have the same weight \(s\).

We give the combinatorial detail needed to align the two partitions. On
any common set of labels with the same strict edge order, two partitions
satisfying the inequalities in (L) are comparable by refinement. Indeed
two blocks, one from each partition, cannot overlap without containment.
For \(x\) in their intersection and \(y,z\) in the respective
differences, the two inequalities on \(xy,xz\) would be opposite. If the
partitions were incomparable, choose \(xy\) internal only in the first
and \(zw\) internal only in the second. Their respective internal blocks
must be disjoint by the containment property. The inequalities comparing
an internal edge with a cross edge wholly outside its block now force
opposite orders of \(xy,zw\).

Apply this observation to the two partitions on the remaining labels
after deleting the merged label. The restricted inequalities still hold.
Their numbers of nonempty blocks are the same, equal to \(r\) if \(s>m\)
and \(r-1\) if \(s=m\). Thus the partitions coincide. If \(s>m\), the
distinguished remnant of weight \(s-m\le q-1\) is unique because all
other weights are at least \(q\). Otherwise the merged label forms its
own part in both orders. Replace the merged label by \(u,v\) in that
common part. To verify (L), \(uv\) is last. Any other required
comparison uses at most one of \(u,v\). Indeed if the internal edge
involves one of them, a relevant cross edge cannot involve the other.
Each comparison therefore holds in at least one of the two orders,
proving the induction. The same refinement argument shows uniqueness of
a partition satisfying (L) with a fixed number of parts in a strict
order.

For tied times and singleton labels, equality implies that every strict
refinement is maximal. We show that adjacent transpositions of tied
edges cannot change the balanced partition. If two different balanced
partitions arose, some pair of their blocks \(A,B\) would overlap
without containment. Otherwise no block could split into two blocks of
the other partition because \(2q>q+1\), and the partitions would
coincide. For every
\(x\in A\cap B,y\in A\setminus B,z\in B\setminus A\), the order of
\(xy,xz\) must reverse. One transposition between consecutive positions
can reverse just one comparison, so the three regions must each be
singletons. Now \(A=\{x,y\}\) and the second partition's block
containing \(y\) contains some \(w\ne y\), necessarily outside \(A\).
The order of \(xy,yw\) must also reverse, a contradiction. As
refinements are connected by adjacent transpositions, their partitions
coincide. The inequalities in (L) for this partition must be strict in
the original times since either order of a tied pair could be chosen.
This finishes Theorem 1.

\subsection{The persistence module at
equality}\label{the-persistence-module-at-equality}

For a maximizing complete filtration with \(n\ge 2r\), denote the parts
by \(P_i\), their reduced zero-chain spaces by
\(W_i=\ker(F^{P_i}\xrightarrow{\sum}F)\), and put
\(U=\bigotimes_i W_i\). Orient cross simplices in part order. The top
cycles \(A_t=H_k(Y_t)\) identify with subspaces of \(U\), increasing
with \(t\), by the final pure join calculation. Let
\(E_i(t)\subset W_i\) be spanned by differences of endpoints of internal
edges present at \(t\), and put

\[
 D_t=\sum_{i=1}^r
 W_1\otimes\cdots\otimes E_i(t)\otimes\cdots\otimes W_r.
\] \textbf{Theorem 2.} There is a natural isomorphism of persistence
modules

\[
 H_k(X_t)\cong A_t/D_t.
\] In particular the rank from \(s\) to \(t\ge s\) is
\(\dim A_s-\dim(A_s\cap D_t)\).

Indeed for an edge \(uv\) in \(P_i\) present at \(t\), (L) provides
every cross edge incident to \(u,v\) and every cross edge between the
other parts. The join of the edge chain \([u,v]\) with any tensor of
reduced zero-cycles of the other parts is therefore a chain in \(X_t\),
with boundary the tensor using \(v-u\) in position \(i\), up to sign.
Thus \(D_t\subseteq A_t\) maps to zero. Conversely, include \(X_t\) into
the join of its induced subcomplexes on the parts. On pure cycles the
induced map is the restriction of

\[
 U\longrightarrow\bigotimes_i(W_i/E_i(t))
\] by the join formula, whose kernel in \(U\) is precisely \(D_t\).
Hence the kernel on \(A_t\) is exactly \(D_t\). Finally, in the sufficiency proof the
injections of birth spaces must be bijections at every index, because
their sums of dimensions are equal. Induction over time shows that
\(A_t\to H_k(X_t)\) is surjective, by lifting the birth quotient and
then the image of the preceding stage. Every map in this argument is
compatible with the inclusions, giving the asserted isomorphism.

A consequence for strict orders is that within the bar-count maximizers
any maximizer of total persistence must pass through the balanced
complete \(r\)-partite graph. Indeed sort all cross edges before all
internal edges, keeping their two relative orders. Condition (L) still
holds. At each index \(A_t\) can only grow and \(D_t\) can only shrink.
If an internal edge preceded a cross edge, the first internal step had
\(\dim D_t>0\) since all parts have size at least two, whereas the
sorted order has \(D_t=0\) at that index. Thus \(\sum_t\dim H_k(X_t)\),
the sum of the interval lengths for unit steps, strictly increases in
this case.

\subsection{Optimizing the internal edges in every
degree}\label{optimizing-the-internal-edges-in-every-degree}

We now impose the bar-count maximum, keep \(n\ge2r\), and use strict
unit steps. By the module formula and the cross-first exchange we may
optimize the cross prefix and the internal tail independently. Here is
an exact algorithm for the tail, including a proof that it attains the
maximum. This optimization has the bar-count constraint throughout. The
unrestricted total-persistence question is different, as illustrated
already for degree one by
\href{https://hexagonmath.org/pdf/2612.02788v1}{Abdul-Hadi, Hexagon
2612.02788v1}.

Write \(p_i=|P_i|\) and \(d_i=p_i-1\). After all cross edges are present
the Betti number is \(\prod_i(c_i-1)\), where \(c_i\) is the current
number of connected components in part \(i\). Each merger of components
lowers its corresponding factor by one.

In each part choose an order which grows a clique one vertex at a time.
This loses nothing. After \(j\) mergers, component sizes have the form
\(1+b_\ell\) with \(\sum_\ell b_\ell=j\), and there can be at most

\[
 \sum_\ell\binom{1+b_\ell}{2}\le\binom{1+j}{2}
\]

edges. The growing-clique order reaches every such capacity. At each
fixed number of edges in the part it has the fewest possible mergers.
Replacing the internal orders in their original slots can therefore only
increase each product.

The \(j\)-th added vertex after the initial one takes \(j\) edges to
join the clique, the first merging two components and the remaining
\(j-1\) leaving all factors unchanged. Move the latter edges immediately
after the first. For each such move, if the other edge changes the
product from \(L\) to \(L'\le L\), moving the unchanged step ahead
replaces \(2L'\) by \(L+L'\). Thus an optimum consists of interleaved
whole blocks \(j=1,\ldots,d_i\), in that order in each part.

A block \(j\) of part \(i\) earns

\[
 a_{ij}\prod_{\ell\ne i}(d_\ell-j_\ell),
 \qquad a_{ij}=j(d_i-j),
\]

where \(j_\ell\) is the number of blocks already used in part \(\ell\).
Its own factor drops by one. Use this rule to compute the optimal tail
sum.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Within each part, start with singleton groups of the sequence
  \(a_{i1},\ldots,a_{i d_i}\). Merge neighboring groups whenever the
  left mean is smaller than the right mean, until all means are
  nonincreasing. Replace each entry in a group by its mean, obtaining
  \(\bar a_{ij}\).
\item
  Order the groups of all parts by nonincreasing mean, respecting the
  order in each part when tied. Process every group uninterrupted, with
  its original blocks in order.
\end{enumerate}

For the proof, each group has every initial segment of mean at most the
whole mean. This holds for singletons and survives every prescribed
merger. For an initial segment crossing the join, adding only a prefix
of the higher-mean group to the lower one yields a mean at most that of
the full union. Hence the modified sequence dominates all original
partial sums, with equality at every group boundary. For any fixed
interleaving the multipliers from other parts weakly decrease along a
given part. Summation by parts shows that replacing \(a\) by \(\bar a\)
can only increase the reward. For the modified scores, exchanging two
consecutive blocks of different parts \(i,\ell\) to put \(i\) first
gains

\[
 (\bar a_{ij}-\bar a_{\ell h})
 \prod_{v\ne i,\ell}(d_v-j_v).
\]

It follows by sorting adjacent inversions that the group order given
above maximizes the modified reward. Within each uninterrupted group its
multiplier stays constant, so the modified and true rewards agree. This
proves optimality for the true tail sum.

\subsection{A direct proof of the cross-prefix formula in the required
multipartite
case}\label{a-direct-proof-of-the-cross-prefix-formula-in-the-required-multipartite-case}

For completeness we prove just the fixed-edge bound needed for the cross
prefix. This avoids any dependency on the general-graph version of
\href{https://drops.dagstuhl.de/storage/00lipics/lipics-vol332-socg2025/html/LIPIcs.SoCG.2025.14/LIPIcs.SoCG.2025.14.html}{Beers--Botnan,
Theorem 16}. Write \(e_s(m)\) for the number of edges of the complete
balanced \(s\)-partite graph on \(m\) vertices, allowing empty parts,
and let

\[
 \Delta_s(m)=e_s(m)-e_s(m-1)=m-\lceil m/s\rceil.
\]

For \(s\ge2\) define \(F_s(0)=0\). Given \(e>0\), choose the unique
\(m\ge2\) with \(e_s(m-1)<e\le e_s(m)\), and put \(t=e-e_s(m-1)\).
Define

\[
 F_s(e)=M_s(m-1)+M_{s-1}(t).
\]

For any \(s\)-partite graph with \(e\) edges, its top Betti number in
degree \(s-1\) is at most \(F_s(e)\). All these values are attained
simultaneously by cycling through parts in vertex order, inserting
possible cross edges by increasing larger endpoint, then increasing
smaller endpoint. Indeed on adding vertex \(m\), its first \(t\)
neighbors form a balanced complete \((s-1)\)-partite graph. The old
complete \(s\)-partite graph on \(m-1\) vertices has a vertex of the
same part as \(m\) if \(m>s\), so the neighbor inclusion factors through
a cone there. The relative homology sequence gives the stated increment.
For \(m\le s\) both terms vanish, and the graph has too few vertices for
a top cycle since it is a subgraph of a simplex on at most \(s\)
vertices. In particular \(F_s\) is nondecreasing and
\(F_s(e_s(m))=M_s(m)\).

For the upper bound, if \(s=2\) let \(b_i\) be one less than the number
of vertices in each nontrivial component and put \(b=\sum_i b_i\). The
edges number at most
\(\sum_i\lfloor(b_i+1)^2/4\rfloor\le \lfloor(b+1)^2/4\rfloor\), by
combining positive summands two at a time. Hence \(b\ge m-1\) and the
cycle rank is \(e-b\le e-(m-1)=F_2(e)\).

For \(s\ge3\) use induction first on \(s\) and then on \(e\). We may
assume \(e>0\). On \(a\) nonisolated vertices the graph has at most
\(e_s(a)\) edges by balancing the parts, so \(a\ge m\). Its least
positive degree \(d\) is at most \(\Delta_s(m)\), by taking a vertex
from a largest part if \(a=m\), or by averaging if \(a>m\). In the
latter case use \(2e_s(m)\le(m+1)\Delta_s(m)\), obtained by writing
\(m=us+b\) with \(0\le b<s\). For \(b=0\) the graph is regular and for
\(b>0\) the excess of the degree sum over \(m\Delta_s(m)\) is
\(u(s-b)\le\Delta_s(m)\).

Delete a vertex of degree \(d\). Its link is \((s-1)\)-partite on \(d\)
vertices, so the top cycles inject into those of the corresponding
complete multipartite graph. Its top Betti number is thus at most
\(M_{s-1}(d)\), including the case of an empty part. The relative
sequence bounds the original Betti number by

\[
 F_s(e-d)+M_{s-1}(d). \tag{3}
\]

The sequence \(M_{s-1}(j)\) has nondecreasing first differences, since
for any \(v\ge2\) the difference \(M_v(j)-M_v(j-1)\) equals
\(M_{v-1}(\Delta_v(j))\) for \(j\ge2\) by the balanced product formula,
and the initial difference is zero. If \(d\le t\), the difference
\(F_s(e)-F_s(e-d)\) is at least \(M_{s-1}(d)\) by this convexity. If
\(t<d\le\Delta_s(m-1)\), the difference consists of the last \(d-t\)
increments of the preceding vertex block and the first \(t\) of the
current one. The former dominate increments \(t+1,\ldots,d\) of
\(M_{s-1}\). This proves the claim in both cases.

It remains that \(d=\Delta_s(m)>\Delta_s(m-1)\) and \(e<e_s(m)\), as
successive \(\Delta_s\) differ by at most one. The strict edge deficit
and the degree-sum inequality force \(a=m\). A largest part has exactly
\(c=\lceil m/s\rceil\) vertices and is completely joined to the rest by
the degree bound. Write \(\ell=e_s(m)-e>0\). Removing that part leaves
\(m-c\) vertices and \(e_{s-1}(m-c)-\ell\) edges. Here \(m\bmod s\ne1\),
so \(\Delta_{s-1}(m-c)=\Delta_s(m)-c\), and a part of size \(c\) can be
removed from a balanced partition of \(m-1\). By the join formula,
induction, and monotonicity of \(F_{s-1}\), the required Betti number is
at most

\[
 \begin{aligned}
 (c-1)\big[&M_{s-1}(m-c-1)\\
 &+M_{s-2}(\max\{0,\Delta_s(m)-c-\ell\})\big].
 \end{aligned}
\]

The first product is \(M_s(m-1)\), by balancing, also when the small
vertex count forces zero. The second is at most
\(M_{s-1}(\Delta_s(m)-\ell)\) by using \(c\) as one proposed part
whenever the term is positive. This is \(M_{s-1}(t)\), proving the
bound.

Consequently the exact optimum of unit-step total persistence among the
bar-count maximizers equals \(\sum_{e=1}^{e_r(n)}F_r(e)\) plus the tail
reward from the preceding section. The sum counts the complete
multipartite stage just once. The result concerns the value and an
attaining order, without asserting uniqueness of that order.

\subsection{A simultaneous extremal theorem over all
degrees}\label{a-simultaneous-extremal-theorem-over-all-degrees}

The same merging argument controls the full vector. It is important here
that averaging (2), with probabilities determined only by the two
masses, works in every degree at once.

For \(n\ge2\) let \(\mathcal C\) range over all chains of partitions of
the \(n\) vertices, starting with one block and ending with singletons,
splitting one block in two at each step. Write \(\pi_h\) for the
partition with \(h\) blocks. Define a vector indexed by positive degrees
\(1\le k\le n-1\) by \[
 f_k(\mathcal C)=\prod_{D\in\pi_{k+1}} (|D|-1).
\] Write \(B=(B_1,\ldots,B_{n-1})\) and use \([0,f]\) for the coordinate
box.

\textbf{Theorem 3.} For either arbitrary edge batches or strict orders
on all edges, the exact convex hull of barcode-count vectors is \[
 \operatorname{conv}\{B\}
   =\operatorname{conv}\bigcup_{\mathcal C}[0,f(\mathcal C)].
\] Each vector \(f(\mathcal C)\) itself occurs for a strict order. Thus
for \emph{any} nonnegative weights \(c_k\) the maximum weighted number
of bars is exactly \[
 \max_{\mathcal C}\sum_{h=2}^{n}c_{h-1}
                   \prod_{D\in\pi_h} (|D|-1).
\] The same formula with negative weights replaced by zero applies to
arbitrary signed weights even for strict orders. This is a joint
constraint and does not assume the individual optima are simultaneously
attainable.

\textbf{Upper bound.} Refine to a complete strict order as in the
filtered vertex argument. At a state with \(h\) labels and latest pair
\(u,v\), merge their blocks. Retain the incident times of \(u\) with
probability \(a/(a+b)\) and of \(v\) with probability \(b/(a+b)\).
Repeat on the induced smaller order. For each \(k<h-1\) the final stage
of the current state has zero homology in degree \(k\). In (2) take the
first inequality with weight \(a/(a+b)\) and the second with weight
\(b/(a+b)\). The two link terms cancel. Hence the expected count in the
next state is at least the current count in that degree. At \(h=k+1\)
the count is exactly the displayed product by the merging argument. Read
the history of the mergers backwards as a chain \(\mathcal C\). For the
same distribution on chains in every degree we have \[
 B_k\le \mathbb E f_k(\mathcal C).
\] If the right side is positive multiply this coordinate of every
sample by \(B_k/\mathbb E f_k\), and otherwise set it to zero. The
resulting vectors lie in their respective boxes and have mean \(B\).
This also proves the bound for every smaller nonnegative vector.

\textbf{Realization for strict orders, including skipped stages.} At
each partition stage take the complete multipartite graph. Its reduced
homology is concentrated in degree \(h-1\). Retaining the initial and
final stages and any subset of the intermediate stages realizes each
corner of the box by batches. We now show that a jump between \emph{any}
two strictly nested partitions can be implemented edge by edge with
exactly the same birth counts.

Suppose the jump goes from \(h\) to \(h'>h\) blocks. Mark an old block
\(D\) that splits into \(d\ge2\) children. Call one child \(A\), choose
\(x\in A\) and \(y\in D\setminus A\). Throughout the jump the whole flag
complex is a join over old blocks.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Inside \(D\) connect \(x\) to all of \(D\setminus A\), then connect
  each of \(A\setminus\{x\}\) to \(y\). This builds a spanning tree
  using only allowed edges. On \(D\) there are only surjections in
  reduced degree zero and no higher homology. Tensoring with the other
  old factors gives no births.
\item
  Hold this tree fixed while filling in every required edge of every
  other old block. The join has zero reduced homology throughout because
  the tree factor is contractible.
\item
  Insert all required edges among the children in \(D\setminus A\). The
  result at each step on \(D\) is a cone with apex \(x\) and pendant
  vertices attached to \(y\), still contractible.
\item
  For each \(v\in A\setminus\{x\}\) in turn, complete its neighbors in
  \(D\setminus A\). Starting from \(y\), first include one vertex of
  each remaining child there, then any others. At every step for this
  vertex its link in the factor on \(D\) is a complete multipartite
  graph's flag complex. Until every one of the \(d-1\) children is
  represented it is a nonempty simplex. Afterwards its reduced homology
  is confined to degree \(d-2\). This includes \(d=2\). The inclusion of
  the link into the deletion of \(v\) factors through the cone with apex
  \(x\), and that deletion stays fixed while processing \(v\). The pair
  sequence thus gives a natural short exact sequence with the deletion
  homology on the left and shifted reduced link homology on the right.
  The maps on the latter are injective in degree \(d-1\) after shifting,
  by the dimension bound on the link. Starting from the contractible
  stage, induction on \(v\) shows that the factor on \(D\) has only
  degree \(d-1\) reduced homology and all its maps there are injective
  during this step. The other factors in step 4 are the final joins of
  their respective child sets. Hence the only births in the jump are in
  degree \(h'-1\), with number equal to the terminal product. If the
  marked factor has a singleton child and is acyclic at completion, the
  same argument gives zero births. When there is only one old block no
  other join factors are needed. Concatenate these refinements to
  realize every corner by strict orders. This proves the two convex hull
  assertions and the optimization formula, independently of the field.
\end{enumerate}

\textbf{Exact finite computation.} One can maximize by a recursion on
integer partitions starting at \((n)\). At the partition \(\lambda\)
with \(h\) parts, add the current contribution (zero for \(h=1\)) to the
maximum continuation among all replacements of one part \(b\ge2\) by
\(u,b-u\) with \(1\le u\le b/2\). Use continuation zero at the terminal
partition. This follows by conditioning on the first split. Only the
part sizes enter.

For example at \(n=12\), individual maxima in degrees 1 and 2 are 25 and
27. The first requires the two parts \(6,6\) and the second requires
\(4,4,4\), which cannot occur in one chain. In fact \(B_1+B_2\le48\).
Write the three parts as \(a,b,c\), where \(a,b\) came from splitting a
single part. The sum is \[
 (c-1)\big[(a+b-1)+(a-1)(b-1)\big]=ab(c-1)\le48.
\] Here \(a=b=c=4\) gives 48. More generally for \(k\ge1\) and
\(n\ge2k+2\), \[
 \max (B_k+B_{k+1})=
 \left\lfloor\frac{n-k}{k+2}\right\rfloor^{k+2-b}
 \left\lceil\frac{n-k}{k+2}\right\rceil^{b},
 \qquad b=(n-k)\bmod(k+2).
\] In a chain let \(a,b'\) be the two new sizes in the split from
\(k+1\) to \(k+2\) parts. The sum of the two products is
\(ab'\prod_{\ell=1}^{k}(c_\ell-1)\) for the unchanged sizes \(c_\ell\).
These \(k+2\) factors sum to \(n-k\). Balancing gives the claimed
formula, realized by merging the first two factors at the earlier stage
and adding one to each remaining factor for its block size. For smaller
\(n\) both counts are zero.

The unrestricted maximization of total persistence is not considered
here.

AI tools used: ChatGPT

\end{document}